\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=23mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{titlesec}
\definecolor{ink}{HTML}{105559}
\definecolor{muted}{HTML}{466471}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Optimal memoryless stopping and the gain from one stored observation in Robbins' problem},pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex}{.7ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus 0.5ex}{.6ex}
\setlist{nosep,leftmargin=1.6em}
\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}
\newtheorem{theorem}{Theorem}

\numberwithin{equation}{section}
\title{Optimal memoryless stopping and the gain from one stored observation in Robbins' problem}
\author{Wentao Meng (contributor)}
\date{15 December 2026}
\begin{document}
{\noindent\small\color{muted} OPTIMAL STOPPING \enspace / \enspace RESEARCH PREPRINT\hfill 15 December 2026\par}
\vspace{0.7em}
{\noindent\LARGE\bfseries Optimal memoryless stopping and the gain from one stored observation in Robbins' problem\par}
\vspace{0.55em}
{\noindent\color{ink} Wentao Meng, contributor \hfill \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}\par}
{\noindent\color{ink}\rule{\linewidth}{.7pt}\par}

\begin{abstract}
We solve the memoryless expected-rank problem on a planar Poisson strip by changing time to cumulative acceptance intensity. The objective becomes an integral of strictly convex functions of differences of log reciprocal thresholds. A contraction and a scalar normalization determine the unique optimal rule up to null sets. We prove convergence from the compulsory-choice finite model and give an integer certificate enclosing the optimum in an interval of width $10^{-56}$ near $2.32659907658$. An explicit policy retaining only the running minimum has expected rank at most $2.319380494792$. The resulting improvement over the best memoryless value exceeds $0.00721858$ in the Poisson model and in the limit inferior for finite samples. We do not determine the optimum over all one-observation policies.
\end{abstract}

\noindent{\small\textbf{Provenance.} This work was primarily generated with OpenAI Codex, which developed the mathematical arguments, prepared the manuscript and worked on the computational checks. A human has checked and understood some parts of the contribution. The results have not been externally refereed.}\par

\section{Problem and results}
An observer sees $n$ independent uniform scores on $[0,1]$ in sequence and must choose one on arrival, taking the last if necessary. Loss is final rank, with rank one for the minimum. A memoryless decision, conditional on still searching, uses only the current score, index and an independent read-only random seed. Write $W_n$ for the infimum of expected rank in this class. In the Poisson formulation a unit intensity process on $[0,1)\times[0,\infty)$ presents points $(t,z)$ in chronological order. The rule must select a point almost surely. Rank counts the selected point and all points of smaller height on the whole strip. Write $W$ for the corresponding memoryless infimum. Accepting sets are measurable and admit a first accepted point. Values of decisions on null sets are immaterial.

Bruss and Ferguson \cite{bf} and Assaf and Samuel-Cahn \cite{asc} studied the finite and limiting problems. Gnedin \cite{gnedin} gave the Poisson formulation, a rearrangement and a variational equation, and proved strict improvement under full information. Rubtsov \cite{rub} proved existence of a memoryless optimizer and strict improvement using record information, and asked for quantitative estimates. Our contributions are a global convex formulation, an explicit characterization with uniqueness and numerical error control, and a certified gap for one stored observation. The record indicator and the value of the running minimum give different information. Our policy uses the latter. The old numerical estimate $2.32659$ is consistent with our enclosure.

\begin{theorem}\label{ml:main}
We have $W_n\to W$. The Poisson optimum is attained uniquely up to null sets by accepting the first $z\le f_*(t)$. The boundary is continuous and strictly increasing with $(1-t)f_*(t)\to2$. For $\lambda\in[2,6]$ and measurable $1/4\le h\le1$ on $[0,1]$ put
\begin{align}
 A_h(x)&=1+\frac{2}{x^2}\int_0^x s^2 h(s)\dd s,\qquad
 B_{\lambda,h}(x)=\lambda+2x^2\int_x^1\frac{\dd s}{s^2 h(s)},\\
 T_\lambda h&=\sqrt{A_h/B_{\lambda,h}}.
\end{align}
Values at zero are continuous limits. Iteration from any such $h$ converges uniformly to the unique fixed point $h_\lambda$. Exactly one $\lambda_*$ solves $2\int_0^1 h_{\lambda_*}=1$. Writing $h_*=h_{\lambda_*}$ gives
\begin{equation}\label{answer}
 t=2\int_x^1 h_*(s)\dd s,\qquad f_*(t)=\frac1{x h_*(x)},\qquad W=\lambda_*h_*(1).
\end{equation}
With the numerical verification in Section~\ref{integer}, $w_0\le W\le w_0+10^{-56}$, where
\[
 w_0=2.32659907658083583728886713909922743698738939074968136676.
\]
\end{theorem}
Let $V_1,V_{1,n}$ allow one previous original value, which can be retained, replaced by the new observation or discarded, with no auxiliary state labels. The clock, policy table and independent read-only seed remain available.
\begin{theorem}\label{one:main}
The running-minimum rule $\pi$ defined in Section~\ref{one} satisfies
\[
 2.319380494781\le \E R_\pi\le2.319380494792.
\]
Consequently $W-V_1>0.00721858$ and $\liminf_{n\to\infty}(W_n-V_{1,n})>0.00721858$.
\end{theorem}

\section{A convex integral in a new time variable}
\subsection{Rearranging the acceptance sets}
Fix the independent seed. For acceptance sets $E_t$ of lengths $f(t)$ put
$F(t)=\int_0^t f(s)\dd s$ and $\rho(t)=\exp[-F(t)]$. For a rule admitting an almost surely finite first acceptance, $F$ is locally absolutely continuous on an initial interval $[0,t_*)$, with $F(0)=0$ and $F(t)\uparrow\infty$ as $t\uparrow t_*\le1$. Indeed $\rho$ is the survival function of the first acceptance time, which has no atoms, including at zero or a possible endpoint. A sudden change from finite cumulative intensity to infinite intensity would contradict this continuity.

Given acceptance at $t$, height is uniform in $E_t$, with the earlier process unrestricted off its acceptance sets. The expected loss at height $y$ is
\[
 1+(1-t)y+\int_0^t |[0,y)\setminus E_s|\dd s
 \ \ge\ 1+(1-t)y+\int_0^t(y-f(s))_+\dd s.
\]
The right side is strictly increasing in $y$. Replacing every set by $[0,f(t)]$ thus cannot increase loss, and equality requires intervals up to null sets wherever survival is positive. The resulting risk formula \cite{gnedin,rub} is
\begin{equation}\label{basic}
 L(f)=1+\frac12\int_0^{t_*}\rho(t)\left[(1-t)f(t)^2+
 \int_0^t(f(t)-f(s))_+^2\dd s\right]\dd t.
\end{equation}
No monotonicity of the threshold is assumed here.

\subsection{Times with zero intensity}
Let $u=F(t)$, let $t(u)$ be a generalized inverse and put $r(u)=1/f(t(u))$ almost everywhere. By the change of variables for monotone absolutely continuous functions, the image of $f(t)\dd t$ is $\dd u$ and the image of $\dd t$ restricted to $f>0$, $t<t_*$, is $r(u)\dd u$. One can first check this on intervals of $u$ and then approximate nonnegative integrands. Flat intervals and the remaining zero-derivative set carry no intensity. Thus $0<r<\infty$ almost everywhere and $m=\int_0^\infty r\le1$. Put $\sigma=1-m$, which includes all time after $t_*$.

A unit of unused time after selection contributes $f(t)^2$ inside the brackets of \eqref{basic} per unit time. An unused time before selection has the same contribution through the past term. Write $q(u)=\exp(-u)$ and
\[
 \Phi(z)=\begin{cases}\exp(z)+\exp(-z)-2,&z\le0,\\0,&z>0,\end{cases}
 \quad K_{u,v}(z)=q(u)\exp(z)+q(v)\Phi(z).
\]
For $u<v$ set $z=\log r(v)-\log r(u)$. Pairing the future term at $u$ with the past term at $v$ gives
\begin{equation}\label{pair}
 2(L(f)-1)=\sigma\int_0^\infty\frac{q(u)}{r(u)}\dd u+
 \iint_{0<u<v}K_{u,v}\big(\log r(v)-\log r(u)\big)\dd u\dd v .
\end{equation}
For $\sigma=0$ take the first term to be zero. Each $K_{u,v}$ is strictly convex and continuously differentiable, including at zero. Since $\Phi(z)\ge\exp(-z)-2$, the double integral is at least $m\int q/r-2$. Finite risk thus implies $\int q/r<\infty$. Scaling $r$ by a common factor preserves every difference of logarithms. This permits us to impose $\int r=1$ on the candidate.

\section{Construction and optimality}
\subsection{Contraction and normalization}
Use the complete metric $\|\log h-\log g\|_\infty$, with supremum over the entire interval. We have
\begin{equation}\label{box}
 0\le A_h-1\le2x/3,\qquad 0\le B_{\lambda,h}-\lambda\le8x(1-x)\le2.
\end{equation}
Thus $T_\lambda$ maps the box of measurable functions to continuous functions in that box. On the segment between $\log h$ and $\log g$, the absolute derivative of $\log A$ is bounded by $(A-1)\|\log h-\log g\|_\infty/A$, and that of $\log B$ has factor $(B-\lambda)/B$. The factors are bounded by $2/5$ and $1/2$. Hence
\[
 \|\log T_\lambda h-\log T_\lambda g\|_\infty\le(9/20)\|\log h-\log g\|_\infty.
\]
The contraction theorem gives the fixed point. As the absolute partial derivative of $\log T_\lambda h$ with respect to $\lambda$ is at most $1/4$, it also gives
$\|\log h_{\lambda_1}-\log h_{\lambda_2}\|_\infty\le|\lambda_1-\lambda_2|/2$.

The map increases weakly with its function argument and decreases strictly in $\lambda$. For $\lambda_2>\lambda_1$, iterating $T_{\lambda_2}$ from $h_{\lambda_1}$ yields a decreasing sequence. With $m(\lambda)=2\int_0^1h_\lambda$,
\[
 h_{\lambda_2}\le\sqrt{\frac{\lambda_1+2}{\lambda_2+2}}\,h_{\lambda_1},\qquad
 m(\lambda_1)-m(\lambda_2)\ge\frac{\lambda_2-\lambda_1}{32}.
\]
Here $m(\lambda_1)\ge1/2$ and $1-\sqrt{1-s}\ge s/2$. By \eqref{box}, $h_2\ge1/2$ strictly near zero, and $h_6\le\sqrt{5/18}$. Substitution in $A$ improves the latter to $\sqrt{(1+2\sqrt{5/18}/3)/6}<1/2$. This proves existence and uniqueness of the normalization.

\subsection{Monotonicity}
Set $x=\exp(-u/2)$ and $r_*(u)=xh_*(x)$, so $\int r_*=1$. Put
\[
 A(u)=q(u)+\int_u^\infty q(v)r_*(v)\dd v,\quad
 B(u)=\lambda_*+q(u)\int_0^u\frac{\dd v}{r_*(v)} .
\]
Then $A=q A_{h_*}(x)$, $B=B_{\lambda_*,h_*}(x)$ and $r_*^2=A/B$. Integrating $A/r_*=r_*B$ cancels identical double integrals on a triangle, giving
\begin{equation}\label{lambda}
 \lambda_*=\int_0^\infty q(u)/r_*(u)\dd u .
\end{equation}
The integrals converge since $\sqrt q/4\le r_*\le\sqrt q$. Differentiation gives
\[
 2r_*'/r_*=1-\lambda_*/B-q/A-2qr_*/A<0,
\]
using $\lambda_*/B\ge1/2$ and $q/A\ge3/5$. The time change $t=\int_0^u r_*$ gives a strictly increasing boundary $f_*(t)=1/r_*(u)$ with infinite total intensity. Continuity at $x=0$ and $h_*(0)=1/\sqrt{\lambda_*}$ give $(1-t)f_*(t)\to2$.

\subsection{Global minimality}
For a finite-risk competitor put $d(u)=\log(r(u)/r_*(u))$ and $z_*=\log(r_*(v)/r_*(u))<0$ when $u<v$. Convexity gives
\[
 K_{u,v}(z_*+d(v)-d(u))\ge K_{u,v}(z_*)+K'_{u,v}(z_*)[d(v)-d(u)].
\]
Using $K'_{u,v}(z_*)=[q(u)+q(v)]r_*(v)/r_*(u)-q(v)r_*(u)/r_*(v)$, the coefficient of $d(u)$ after integration is
\[
 r_*(u)\left\{\int_0^\infty\frac{q(v)}{r_*(v)}\dd v
       +q(u)\int_0^u\frac{\dd v}{r_*(v)}\right\}
 -\frac{q(u)\int_0^\infty r_*(v)\dd v+\int_u^\infty q(v)r_*(v)\dd v}{r_*(u)}=0
\]
by \eqref{lambda}. Fubini applies because the absolute coefficients integrated over the other variable are bounded by $C\sqrt{q(u)}$, and $\sqrt q\,|d|\le C(\sqrt q+r+q/r)$ is integrable. Equation \eqref{pair} gives global optimality. Equality forces $\sigma=0$ and $d(u)=d(v)$ for almost every pair. Thus $d$ is constant almost everywhere, and normalization gives $r=r_*$. With no unused time, the inverse is $t(u)=\int_0^u r$, proving uniqueness. A randomized optimum must be optimal for almost every fixed seed.

\subsection{Value}
Since $r_*$ decreases, all pairwise differences in \eqref{pair} are negative. Expanding $\Phi$ cancels the constant term and gives
\[
 2W=\int_0^\infty \big[q(u)/r_*(u)+r_*(u)(B(u)-\lambda_*)\big]\dd u.
\]
As $A'=-q(1+r_*)$ and $B'=\lambda_*-B+q/r_*$, the integrand equals $-2(\sqrt{AB})'$. At infinity $A\to0$ and $B$ is bounded. At zero $B(0)=\lambda_*$. Thus $W=\sqrt{A(0)\lambda_*}=\lambda_*r_*(0)$.

\section{Compulsory choice in finite samples}
Divide the Poisson strip into $n$ time cells of equal length. Their minima $Z_i$ give independent uniforms $1-\exp(-Z_i/n)$. Conditional on a cell minimum one can complete the Poisson configuration of the cell with its own independent seed. Accept the first cell with a point below $f_*$, choosing the last cell if necessary. The cell minimum has rank among minima at most the rank selected by the Poisson rule, so $W_n\le W$.

Conversely fix a seed. Left rearrangement at each step cannot increase risk, by the argument for \eqref{basic} with the conditional uniform distribution on the complement of each earlier acceptance set. Write thresholds as $a_i$, with $a_n=1$ and $s_i=\prod_{j<i}(1-a_j)$. Direct integration gives
\begin{equation}\label{finite}
 1+\frac12\sum_{i=1}^n s_i\left[(n-i)a_i^2+\sum_{j<i}\frac{(a_i-a_j)_+^2}{1-a_j}\right].
\end{equation}
Use zero at unreachable steps, or cancel denominators against $s_i$. The resulting continuous objective on the compact cube attains its minimum. We may sort thresholds in increasing order. For adjacent $a>b$ with $s_i>0$ let $P(x)=\sum_{j<i}(x-a_j)_+^2/(1-a_j)$. The objective before interchange minus the one after, in units of $s_i/2$, is
\[
 2b(a-b)+(n-i-1)ab(a-b)+bP(a)-aP(b)\ge0,
\]
since $(x-c)_+^2/x$ is nondecreasing for $x>0$. Unreachable steps may use threshold one.

Along a subsequence realizing $\liminf W_n$ put $f_n(t)=na_i$ on $[(i-1)/n,i/n)$. Helly selection applied to $f_n/(1+f_n)$ gives an almost everywhere monotone limit $f$ of $f_n$ with values in $[0,\infty]$. Linearly interpolate the $s_i$ at the left endpoints, with final value zero. For every $b<1$ the squared derivative has uniformly bounded integral on $[0,b]$, since for all sufficiently large $n$,
\[
 \sum_{i\le bn+1} n(s_i a_i)^2\le\frac2{1-b}\sum_i s_i(n-i)a_i^2.
\]
Pass to a further subsequence converging locally uniformly to continuous survival $\rho$ with $\rho(0)=1$.

Let $t_*$ be the onset of infinite $f$, using $1$ if absent. On compact intervals before $t_*$, a continuity point to the right bounds $f_n$, so expansion of $\log(1-a_i)$ gives $\rho(t)=\exp(-\int_0^t f)$. When $t_*<1$, Fatou and $1-a_i\le\exp(-a_i)$ give $\rho(t)=0$ for $t>t_*$. Continuity excludes $t_*=0$ and gives $\rho(t_* -)=0$. If $t_*=1$, write $X$ for the selected score and $R$ for its rank. On $\{nX>z,R\le z/2\}$ the number of scores below $z/n$ is smaller than $z/2$, of probability at most $\exp(-z/8)$ for $z\le n$. Integration gives $n\E X\le2W_n+8$. Given arrival at step $i$, the score selected is at least the minimum of the remaining independent uniforms. Thus $s_i\le(2W+8)(n-i+2)/n$, so again $\rho(1-)=0$.

In the step-integral form of \eqref{finite}, the future integrand on cell $i$ is $s_i(1-i/n)f_n(t)^2$. On the rectangle of cells $j<i$, the past integrand is $s_i(f_n(t)-f_n(s))_+^2/(1-a_j)$. Almost everywhere for $0<s<t<t_*$ the corresponding integrands converge to those of \eqref{basic}. Fatou now gives $W\le L(f)\le\liminf W_n$.

\section{A finite certificate for the memoryless value}\label{integer}
Suppose $1/4\le H\le1$, $2\le\lambda\le6$ and $0<\varepsilon\le1/4$ satisfy
\[
 \left|2\int_0^1 H-1\right|\le\varepsilon,\qquad
 \|H^2B_{\lambda,H}-A_H\|_\infty\le\varepsilon.
\]
Since $A_H\ge1$, the residual in the log metric is at most $\varepsilon$. Contraction bounds the distance to $h_\lambda$ by $2\varepsilon$, which also bounds the ordinary uniform error. Thus $|m(\lambda)-1|\le5\varepsilon$ and the slope and continuity estimates give
\[
 |\lambda-\lambda_*|\le160\varepsilon,\quad
 \|H-h_*\|_\infty\le82\varepsilon,\quad
 |\lambda H(1)-W|\le1000\varepsilon .
\]
The file \texttt{ml\_witness.json} specifies $H,\lambda$ by integers with common scale $10^{78}$. On each interval $[2^{-i-1},2^{-i}]$, $0\le i<N=218$, set $\delta_i=2^{-i-2}$, $x=\delta_i(3+z)$, $-1\le z\le1$ and $w(z)=(3+z)^2$. Here $H=P_i(z)$ of degree at most 144, and $H=h_0$ on the remaining interval at zero. Either endpoint convention works as both sides are tested. The sum $|P|_1$ of absolute coefficient values bounds $|P|$ on this domain. Use the constant coefficient plus or minus the remaining norm for the box test, and integrate coefficients for the mass.

Construct polynomial approximations $Q_i$ to $1/(wP_i)$, checking $\eta=\max_i|wP_iQ_i-1|_1$. Since $wP_i\ge1$, this also bounds the reciprocal error. Define
\[
 L_i=\delta_i^{-3}\int_0^{2\delta_i}x^2H(x)\dd x,\quad
 R_i=\delta_i\int_{4\delta_i}^1\frac{\dd x}{x^2 H(x)} .
\]
Use $L_{N-1}=8h_0/3$, $\widehat R_0=R_0=0$ and
\[
 L_{i-1}=\frac18\left(L_i+\int_{-1}^1wP_i\right),\qquad
 \widehat R_{i+1}=\frac12\left(\widehat R_i+\int_{-1}^1 Q_i\right).
\]
Thus $|R_i-\widehat R_i|\le2\eta$. With $U_i=L_i+\int_{-1}^z wP_i$, $V_i=\widehat R_i+\int_z^1 Q_i$ and $\widehat B_i=\lambda+2\delta_i w V_i$ we have $A_H=1+2\delta_i U_i/w$ and $|\widehat B_i-B_{\lambda,H}|\le32\eta$. Each panel residual is at most
\[
 \tfrac14|wP_i^2\widehat B_i-w-2\delta_i U_i|_1+32\eta .
\]
On the constant interval use $|\lambda h_0^2-1|+9\cdot2^{-N}$ from \eqref{box}. The integer verifier uses an additional primitive denominator $\operatorname{lcm}(1,\ldots,147)\,2^{3N+4}$ and checks exact divisions. It gives mass error at most $10^{-74}$, constant-interval residual at most $10^{-64}$, $\eta\le10^{-66}$ and the first term of the panel bound at most $10^{-68}$. Thus $\varepsilon=10^{-64}$ suffices. Rounding the two ends of $\lambda H(1)\pm10^{-61}$ outward gives Theorem~\ref{ml:main}.

\section{A policy with a single stored minimum}\label{one}
Set $z_0=17/10$. The file \texttt{one\_rule.json} specifies all parameters as integers in units of $10^{-6}$. Its 185 nodes interpolate a continuous piecewise linear function $a(z)$ from $z_0$ to 13, constant thereafter. For each interval including its left endpoint only, the table lists three numbers $c_j$. Set
\[
 h_z(x)=1+\sum_{j=1}^3c_j(x^j-1),\qquad b(z)=2\int_0^1h_z(x)\dd x,\qquad s(z)=1-a(z)/z.
\]
At $z\ge13$ take $h_z=1$, $b=2$. The checks below give $7/5\le b\le a\le3$, $a(z_0)=z_0$, continuous strictly increasing $s$ with range $[0,1)$, $2/5\le h_z\le8/5$ on $[0,1]$, and $xh_z(x)$ strictly increasing to one. Write $f=s^{-1}$.

With remaining time $r=1-t$ and previous minimum $z$ (initially $+\infty$), accept at or below the following threshold $G(t,z)$:
\begin{enumerate}
 \item For $z>f(t)$, use $f(t)$.
 \item For $z\le f(t)$ and $rz\ge b(z)$, use $z$.
 \item Otherwise solve $2\int_0^x h_z(u)\dd u=rz$ for $0<x<1$ and use $z/(xh_z(x))$.
\end{enumerate}
On rejection update the minimum. The stored value is at least $z_0$ on active paths. In the last two cases it will stay unchanged while waiting. No indicator of the current phase is needed. On every active path,
\begin{equation}\label{env}
 7/(5r)\le G(t,z)\le8/r.
\end{equation}
The first two cases use $rf(t)=a(f(t))$ and $b(z)\le rz\le a(z)$ respectively. In the third, $rG=2\int_0^xh_z(u)\dd u/(xh_z(x))$, bounded above by the box constraints and below by the polynomial check in Section~\ref{onecheck}. This ensures eventual selection. On any time interval bounded away from one, only finitely many points of bounded height are needed to implement the rule.

\subsection{Meeting a previously rejected minimum}
At time $t$, surviving in case 1 means that all earlier heights exceed $f(t)$, by monotonicity. The probability is $\exp(-tf(t))$. Acceptance at $y\le f(t)$ then has conditional cost $1+(1-t)y$. The contribution is
\[
 R_{\rm pre}=\int_0^1\ee^{-tf(t)}[f(t)+(1-t)f(t)^2/2]\dd t.
\]
Alternatively the moving threshold first meets an old minimum $z$ at $s(z)$. Its density is $s(z)\ee^{-s(z)z}$: insert a point at height $z$, time $u<s(z)$, and require no point in $[0,s(z))\times[0,z)$. This excludes any earlier acceptance or meeting, and each path with a meeting has exactly one such point. The Poisson summation formula, integrating over $u$, gives the density. The past above $z$ is unrestricted. The inserted point contributes to rank.

Suppress the argument $z$ in $a,b,h$. From remaining time $a/z$ to $b/z$ only heights below $z$ are accepted. Conditional on survival until remaining time $b/z$, denote the risk from then on by $C(z)$. Starting from the meeting, the risk is
\[
 R_{\rm hit}(z)=\int_b^a\ee^{u-a}(1+u/2)\dd u+\ee^{b-a} C(z)
 =\frac{1+a}{2}+\ee^{b-a}\left(C(z)-\frac{1+b}{2}\right).
\]
Here $u$ is remaining time multiplied by $z$. In the last phase $|\dd t|=2h(x)\dd x/z$, $g=g(t)=z/(xh(x))$ increases as $x$ falls from one to zero, and survival is $x^2$. Write $t_0=1-b/z$. Conditional on acceptance at $t$, average over the uniform height in $[0,g]$ to get
\[
 1+\frac{(1-t)g}{2}+1-\frac zg+
 \frac{t_0(g-z)^2}{2g}+\frac1{2g}\int_{t_0}^t(g-g(u))^2\dd u .
\]
These terms count the selected point, future points, the stored minimum, earlier points above it before $t_0$, and rejected points after $t_0$. Define $J(x)=\int_0^1 v^2h(xv)\dd v$ and $c=\int_0^1x^2h(x)\dd x$. Averaging with $2x\dd x$ yields
\begin{equation}\label{C}
 C(z)=1-z+b+(z-b-2)c+\int_0^1\frac{z+2xJ(x)}{h(x)}\dd x.
\end{equation}
Indeed linear terms in $g$ combine to $g/2$, the integral $-\int_{t_0}^t g(u)\dd u=2\log x$ averages to $-1$, and the remaining squared-threshold integral contributes
$2\int_0^1 x^2 h(x)\int_x^1\dd v/(v^2h(v))\dd x=2\int_0^1vJ(v)/h(v)\dd v$.
Thus $C$ is affine on each cell, and $C(z)=2+z/3$ beyond 13.

In $R_{\rm pre}$ change variables to $t=s(z)$. This gives $\ee^{a-z}(1+a/2)(a/z-a')$ as integrand. Add the meeting density times $R_{\rm hit}$ and integrate by parts using
$(\ee^{a-z}(1+a)/2)'=\ee^{a-z}[(1+a/2)a'-(1+a)/2]$.
Continuity of $a$ cancels the internal boundary terms, giving
\begin{equation}\label{risk}
 \E R_\pi=\frac{1+z_0}{2}+\int_{z_0}^\infty\!
 \left[\frac{a\ee^{a-z}}{2z}+
 \left(1-\frac az\right)\ee^{b-z}\left(C(z)-\frac{1+b}{2}\right)\right]\dd z .
\end{equation}

\subsection{Finite-sample implementation}
Transform $U_i$ to $Y_i=-n\log(1-U_i)$, apply the same rule at $(i-1)/n$ and force the last acceptance. Store the original minimum, applying the transformation only for comparisons. Couple the $Y_i$ to the minima of the Poisson cells. Up to any fixed $t<1$, only a bounded strip matters by \eqref{env}. Its points eventually lie in distinct cells almost surely. Earlier minima above this strip are immaterial. Each comparison converges because $G$ is continuous in time at the joins, and realized values avoid thresholds and fixed height nodes almost surely. Applying this on a countable sequence of horizons approaching one, the actual selected point eventually matches the Poisson choice. The finitely many lower points eventually occupy distinct cells too, giving almost sure rank convergence.

With $k$ observations left, survival is at most $\exp[-(7/5)\sum_{j=k+1}^n1/j]\le C(k/n)^{7/5}$. Normal acceptance takes height at most $8n/k$, so its contribution to the height tail at $y$ is at most $C(1+y)^{-7/5}$. The final forced cell is reached with probability $O(n^{-7/5})$ and its minimum is an independent exponential of mean $n$. Selected heights have uniformly bounded $6/5$ moments. Simultaneously for every $y$, the count of Poisson points below $y$ is bounded by $2y+Z$ for some exponentially tailed $Z$, by a union bound at integer heights. Hence ranks are uniformly integrable, so expected ranks converge to \eqref{risk}. Together with $W_n\to W$ this proves the finite-sample gap once the numerical estimates below are established.

\section{Checking the running-minimum risk}\label{onecheck}
On each cell $[l,r]$ with endpoint values $u,v$ the verifier checks
$0\le v-u<r-l$, $ur>vl$, $7/5\le b\le u\le v\le3$, $u\le l$ and $v\le r$. In particular $s$ increases strictly. For $P(x)=\sum p_ix^i$ of degree at most three put $B_j=\sum_{i=0}^jp_i\binom ji/\binom3i$. Then $P=\sum B_j\binom3j x^j(1-x)^{3-j}$. The extremal coefficients bound the range, applied to $h,(xh)'$ and $2\int_0^x h(v)\dd v/x-(7/5)h(x)$.

If $p_j$ are the coefficients of $h$, then $J(x)=\sum p_jx^j/(j+3)$. Replace $1/h$ in \eqref{C} by $\sum_{j=0}^{88}(1-h)^j$, with error at most $(5/2)(3/5)^{89}<10^{-18}$. Integrate termwise exactly. Since $2xJ(x)\le16/15$, truncating the affine coefficients down to 17 decimals gives errors less than $10^{-16}$ each. Their computed magnitudes are below 6 and 2 respectively.

Add unit cells from 13 to 50. Put $z=l+dt$ where $d=r-l$, $0\le t\le1$. All cells have $0<d\le1$, $d/l\le1/4$. The following bounds control \eqref{risk}.
\begin{enumerate}
\item Each exponential has form $\exp(-c)\exp(-mt)$, $0\le c\le50$, $0\le m\le1$. Use the degree 200 Taylor polynomial and truncate to 22 decimals for the first factor, and degree 24 for the second. The remainder bounds $50^{201}/201!$ and $1/25!$ are below $10^{-22}$ each. Combined error is below $4\cdot10^{-22}$.
\item Use $l^{-1}\sum_{j=0}^{28}(-dt/l)^j$ for $1/z$. Error is at most $4^{-29}<4\cdot10^{-18}$, giving error below $12\cdot10^{-18}$ for $a/z$.
\item The final affine factor has magnitude below 109 and error at most $51\cdot10^{-16}$. Using $0\le a/z\le1$, telescoping the factor replacements bounds the integrand error by
\[
 110\cdot4\cdot10^{-22}+111\cdot12\cdot10^{-18}+2\cdot51\cdot10^{-16}<10^{-13}-10^{-18}.
\]
Integrate in $t$, truncate down to 18 decimals and multiply by $d$. Total absolute error through 50 is at most $50\cdot10^{-13}$.
\item For $z\ge50$, $b=2$, $C=2+z/3$ and $2\le a\le3$. The integrand lies between zero and $(z+1)\ee^{3-z}$. The omitted tail is below $52\ee^{-47}<10^{-17}$.
\end{enumerate}
Rounding outwards gives the stated bounds for $\E R_\pi$. Subtracting the upper endpoint from the lower bound on $W$ proves Theorem~\ref{one:main}.

\paragraph{Reproduction.} From the ancillary directory use Python 3.10 or later with its standard library:
\begin{verbatim}
python -B ml_verify.py --digits 56
python -B one_verify.py
\end{verbatim}
Both verifiers use exact integers and rational numbers. The witness and the table specify the input. Their generation procedures are unnecessary for checking the bounds. The computation checks the finite inequalities conditional on the analytic reductions above.

\end{document}